\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\title{The partition strategy is optimal on every star:\\ a booby trap conjecture of Lidbetter and Lin}
\author{Vamshi Jandhyala}
\date{1 December 2026 (version 2; version 1: 29 November 2026)\\[2pt] \small Preprint v2, \href{https://doi.org/10.5281/zenodo.24718770}{doi:10.5281/zenodo.24718770}; \texttt{github.com/jvvk/mathematics}, tag \texttt{booby-trap-stars-v2}}

\begin{document}
\maketitle

\begin{abstract}
In the booby trap game of Lidbetter and Lin, a defender hides one trap on a network of total length $1$ and an
attacker chooses a connected subset, collecting its length unless the trap is inside it. Lidbetter and Lin solved
symmetric stars and stars with three arcs, and conjectured that the attacker's \emph{partition strategy} is optimal
on every star, and even on every tree. We prove the conjecture for every star. When all arcs are shorter than
$\frac12$, the value is $W^*=\max_S(n-|S|)/(\sum_{j\notin S}1/a_j+1/a(S))$, and an explicit defender attains it:
the trap goes on arc $j$ with probability $(1-W^*/a_j)^+$, with density $W^*/(a_j-y)^2$ at distance $y$ from the
centre, and otherwise at the centre. Every interval inside an arc then pays at most $W^*$, and every
connected set through the centre pays at most the guarantee of some partition of the star into connected pieces,
which never exceeds $W^*$. Stars with an arc of length at least $\frac12$ are covered by Lidbetter and Lin's own
Lemma~4. The tree case remains open.
\end{abstract}

\section{A question to try first}

A star has five arcs of lengths $\frac14,\frac14,\frac15,\frac15,\frac1{10}$ meeting at a centre. A defender hides
one booby trap somewhere on it. An attacker picks a connected piece of the star and gains its length, but gains
nothing if the trap is inside the piece. What can the attacker guarantee?

Stop and try it before reading on. One good plan cuts the star into three boxes: the two arcs of length $\frac14$,
and everything else, a connected piece of length $\frac12$ through the centre. Taking each box with probability
proportional to $1/\text{length}$ (so $\frac25,\frac25,\frac15$) earns $\frac15$ wherever the trap is: whichever box
holds the trap, the attacker gains $\frac25\cdot\frac14+\frac15\cdot\frac12$ or $\frac25\cdot\frac14\cdot2$, both
$\frac15$. Can the attacker do better with a cleverer piece? No. If the defender puts the trap at the centre with
probability $\frac35$, and otherwise on one of the long arcs, each with probability $\frac15$ and density
$\frac15/(\frac14-y)^2$ at distance $y\le\frac1{20}$ from the centre, no connected piece earns more than $\frac15$.
This star is neither symmetric nor three-armed, so it is not among the stars solved by Lidbetter and Lin; the
theorem below covers it.

Lidbetter and Lin \cite{LL,LLjournal} introduced continuous booby trap games (a discrete search game with booby traps appears in their earlier work \cite{LLdisc}), solved them on subsets of Euclidean space, on
circles and lines, and (for one trap) on $2$-connected networks, and bounded the value on trees within a factor
$27/25$. For stars they solved the symmetric stars and the stars with three arcs, observed that the attacker's
partition strategy was optimal in every solved example, and conjectured ``that this strategy is optimal for all
star networks, and even for all trees'' \cite[Section~6]{LL}. The journal abstract still describes the star results
as ``a few cases'' \cite{LLjournal}.

\section{The game and the result}

A star has arcs of lengths $a_1\ge a_2\ge\dots\ge a_n>0$, $n\ge3$, with $\sum_ja_j=1$, joined at a centre. The
defender places one trap at a point $X$; the attacker chooses a connected subset $C$ and receives $|C|$ if
$X\notin C$ and $0$ otherwise. For a nonempty set $S$ of arcs put $a(S)=\sum_{j\in S}a_j$ and
\[
W(S)=\frac{n-|S|}{\sum_{j\notin S}1/a_j+1/a(S)},\qquad W^*=\max_{S\ne\varnothing}W(S).
\]
$W(S)$ is the guarantee of a partition of the star into connected boxes, here the arcs outside $S$ and the union of
the arcs in $S$ with the centre: if the boxes have lengths $\ell_1,\dots,\ell_r$ and the attacker takes box $i$
with probability $(1/\ell_i)/D$, $D=\sum_i1/\ell_i$, then exactly one box holds the trap and the payoff is
$(r-1)/D$ whatever the defender does \cite[Section~4]{LL}. The partition strategy is the best such choice of $S$.

\begin{theorem}\label{thm:main}
If $a_1<\frac12$, the value of the game is $W^*$. The partition strategy is optimal for the attacker, and the
following strategy is optimal for the defender: for each arc $j$ with $a_j>W^*$, put the trap on arc $j$ with
probability $m_j=1-W^*/a_j$, with (unconditional) density $W^*/(a_j-y)^2$ at distance $y\in[0,a_j-W^*]$ from the
centre; put it at the centre with the remaining probability.
\end{theorem}

If $a_1\ge\frac12$, the star splits at a point of arc $1$ into two connected halves of length $\frac12$, so the
value is $\frac14$ by \cite[Lemma~4]{LL}, and the partition strategy, which splits the tree at its centroid
\cite[Section~4]{LL}, takes these two halves. With Theorem~\ref{thm:main}, the partition strategy is therefore
optimal on every star. (The formula $W^*$ assumes the centroid is the centre: for arcs $\frac35,\frac15,\frac15$ it
gives $\frac6{25}$, below the value $\frac14$.)

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=9]
  \foreach \ang/\len/\sup in {90/0.25/0.05, 162/0.25/0.05, 234/0.2/0, 306/0.2/0, 18/0.1/0} {
    \draw[thick,gray] (0,0) -- (\ang:\len);
    \ifdim \sup pt>0pt \draw[line width=4pt,red!70] (0,0) -- (\ang:\sup); \fi
  }
  \fill[red!80!black] (0,0) circle (0.012);
  \node[right] at (0.012,0.012) {\small $\frac35$};
  \node at (90:0.29) {\small $\frac14$}; \node at (162:0.29) {\small $\frac14$};
  \node at (234:0.24) {\small $\frac15$}; \node at (306:0.24) {\small $\frac15$}; \node at (18:0.14) {\small $\frac1{10}$};
  \node[align=left,anchor=west] at (0.3,0.12) {\small trap: centre with prob.\ $\frac35$;\\ \small each long arc with prob.\ $\frac15$,\\ \small density $\frac15/(\frac14-y)^2$ on $y\le\frac1{20}$};
  \node[align=left,anchor=west] at (0.3,-0.1) {\small attacker: boxes $\frac14$, $\frac14$ and the rest ($\frac12$)\\ \small with probabilities $\frac25,\frac25,\frac15$};
\end{tikzpicture}
\caption{The opening example: $W^*=\frac15$. The defender's trap lies at the centre or on the thick red segments
next to it. The far part of a long arc beyond distance $x$ pays exactly $(\frac14-x)\cdot\frac{1/5}{1/4-x}=\frac15$
for every $x\le\frac1{20}$: the density is chosen to make every tail of an arc equally unattractive.}
\label{fig:star}
\end{figure}

\section{Proof}

The partition strategy gives value $\ge W^*$, so it remains to show that the defender holds every connected set to
payoff at most $W=W^*$. Every connected set either lies inside one arc (away from the centre) or contains the
centre.

\textbf{Two facts.} (F1) $a_1\le2W$: the partition with $S$ equal to all arcs but arc $1$ gives
$W\ge1/(1/a_1+1/(1-a_1))=a_1(1-a_1)\ge a_1/2$, since $a_1<\frac12$.
(F2) The defender is a probability distribution. Let $P=\{j:a_j>W\}$ and $p=|P|$; if $p\le1$ then
$\sum m_j\le1$ trivially. Otherwise take $j_0\in P$ and $S$ the arcs outside $P$ together with $j_0$. Then
$a(S)\ge a_{j_0}$, so $W\ge W(S)\ge(p-1)/\sum_{j\in P}1/a_j$, that is
$\sum_{j\in P}m_j=p-W\sum_{j\in P}1/a_j\le1$. Integrating the density over $[0,a_j-W]$ gives exactly $m_j$.

\begin{lemma}[sets inside an arc]\label{lem:arc}
Every interval inside one arc pays at most $W$.
\end{lemma}

\begin{proof}
On an arc with $a_j\le W$ there is no trap mass and the payoff is at most $a_j\le W$. Otherwise write $a=a_j$ and
$t=a-W$, so $t\le W$ by (F1). The trap mass on the arc beyond distance $x\le t$ is $1-W/(a-x)$, so the probability
that the trap is \emph{not} in $(x,a]$ is $W/(a-x)$. Let the interval have endpoints $x<z$ (distances from the
centre). If $z-x\le t$, the payoff is at most $t\le W$. Otherwise $z>t$. If $x\le t$, the interval contains all the
arc's mass beyond $x$, so its payoff is $(z-x)\,W/(a-x)\le W$. If $x>t$, it contains no trap mass and has length at
most $a-t=W$. \qedhere
\end{proof}

\textbf{Sets through the centre.} A connected set $C$ containing the centre covers an initial segment of depth $y_j$
of each arc. The trap escapes $C$ only by lying on some arc $j$ beyond depth $y_j$, which has probability
$1-W/(a_j-y_j)$ when $y_j<a_j-W$ and $0$ otherwise. Let $E$ be the set of arcs with positive escape probability and
$b_j=a_j-y_j\in(W,a_j]$ for $j\in E$. If $E$ is empty the payoff is $0$. Otherwise $|C|\le1-\sum_Eb_j$; if this is
$0$ the payoff is $0$, and if it is positive the payoff is at most
\[
\Bigl(1-\sum_{j\in E}b_j\Bigr)\sum_{j\in E}\Bigl(1-\frac W{b_j}\Bigr)\le W
\iff
W\ \ge\ \frac{|E|}{\sum_{j\in E}1/b_j+1/(1-\sum_{j\in E}b_j)} .
\tag{$*$}
\]
The right side of $(*)$ is the guarantee of the partition of the star into the far pieces of the arcs in $E$, of
lengths $b_j$, and the connected rest, which contains the centre. So it suffices to show that no partition of this
kind beats $W$.

\begin{lemma}[no connected partition beats the partition strategy]\label{lem:L}
For every nonempty set $E$ of arcs and all $b_j\in(0,a_j]$ ($j\in E$) with $\sum_Eb_j<1$, inequality $(*)$ holds.
\end{lemma}

\begin{proof}
Fix $E$ with $r=|E|$ and put $\Phi(b)=\sum_E1/b_j+1/(1-\sum_Eb_j)$, a strictly convex function on the region
$\{0<b_j\le a_j,\ \sum b_j<1\}$; we must show $r/\Phi\le W$, so it is enough to minimise $\Phi$. $\Phi$ tends to
infinity as some $b_j\to0$ or $\sum b_j\to1$, so a nonempty sublevel set is compact and $\Phi$ has a minimiser.
Write $c=1-\sum_Eb_j$ for the length of the centre piece. Since $\partial\Phi/\partial b_j=-1/b_j^2+1/c^2$, the
first-order conditions at the minimiser are: $b_j=c$ if $b_j<a_j$, and $a_j\le c$ if $b_j=a_j$. So
$b_j=\min(a_j,c)$.

If no arc is cut ($b_j=a_j$ for all $j\in E$), then $c>0$ forces $E$ to miss some arc, and the partition is the
one with $S$ the complement of $E$: its guarantee is $W(S)\le W$.

If some arc is cut, every piece has length at most $c$ (uncut pieces have $a_j\le c$), and the $r+1$ pieces sum to
$1$, so $c\ge1/(r+1)$; the cut arc has $a_1\ge a_j\ge c\ge1/(r+1)$. By Cauchy--Schwarz the reciprocals of $r+1$
lengths summing to $1$ sum to at least $(r+1)^2$, so the guarantee is at most $r/(r+1)^2=x(1-x)$ with
$x=1/(r+1)$. As $x(1-x)$ increases on $[0,\frac12]$ and $x\le a_1<\frac12$, this is at most $a_1(1-a_1)\le W$
by (F1). \qedhere
\end{proof}

Lemma~\ref{lem:arc}, $(*)$ and Lemma~\ref{lem:L} show that the defender holds every connected set to at most $W^*$.
Together with the partition strategy's guarantee this proves Theorem~\ref{thm:main}. \qed

\begin{remark}
Lemma~\ref{lem:L} says that cutting arcs never beats the partition strategy: a cut at the optimum forces an arc of
length at least $1/(r+1)$, and then the two-box split at the centre (arc~$1$ against the rest) does at least as well. Optimal defender
strategies are not unique: for symmetric stars with an odd number of arcs, Lidbetter and Lin's optimal defender
\cite[Theorem~14]{LL} spreads the trap uniformly on a different segment (of depth $\frac16$ rather than $\frac19$ when
$n=3$). The conjecture for trees remains open.
\end{remark}

\section*{Verification and AI use}

\texttt{verify/certificate.py} (standard library only) computes $W^*$ and the defender exactly for 307 stars
(random rational stars with $n\le5$, symmetric stars with $n\le8$, and the opening example) and checks in rational
arithmetic (F1), (F2), Lemma~\ref{lem:L} at its minimiser and on a grid, and the attacker's payoff from the density
itself for every interval inside an arc and every set through the centre on a rational mesh.
\texttt{verify/independent\_check.py} rechecks by its own route: every star with rational arcs of denominator at most
$24$ and $n\le7$ for Lemma~\ref{lem:L}, and direct density integration for denominators up to $12$ and $n\le5$;
\texttt{verify/boundaries.py} checks boundary cases and symmetric stars up to $n=100$. Version 2 adds a Lean~4 formalisation (folder \texttt{lean/}) of the two guarantees that
make up Theorem~\ref{thm:main}: the partition strategy pays $W^*$ wherever the trap is, and the defender is a
probability distribution under which Lemma~\ref{lem:arc}, $(*)$ and Lemma~\ref{lem:L} hold. The game is not
formalised as a zero-sum game over mixed strategies (payoffs are written through the escape probabilities), and the
case $a_1\ge\frac12$ is not covered. The mathematics is unchanged from version 1. The proof was found by Claude
(Anthropic), which also wrote the certificate and the Lean formalisation; Codex (OpenAI) searched for prior work, checked the proof independently, found a gap in the
first version of Lemma~\ref{lem:arc} and supplied the repair used here, and wrote the independent check. The author
takes responsibility for the content.

\end{document}